\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{\usepackage{url}}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Np}{N^{+}}
\newcommand{\Nm}{N^{-}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\QR}{\mathrm{QR}_7}
\newcommand{\Cay}{\mathrm{Cay}}

\newcommand{\file}[1]{\texttt{#1}}

\title{The oriented Ramsey number $k(3,4) = r(I_3,L_4) = 21$,\\ and thirteen rigid extremal graphs}
\author{Daniel Kirtchakov\\[3pt]
{\normalsize Independent researcher (\texttt{05oz}), no institutional affiliation}\\
{\normalsize daniel@halfounce.io, halfounce.io, ORCID \href{https://orcid.org/0009-0009-5213-4098}{0009-0009-5213-4098}}}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $k(n,m)$ be the least $N$ such that every directed graph on $N$ vertices
contains an independent set of size $n$ or a transitive tournament on $m$
vertices. Erd\H{o}s and Rado asked for this number in 1967 (problem 112 of
the Erd\H{o}s problems collection), and it equals the oriented Ramsey number
$r(I_n,L_m)$ studied by Bermond and by Ihringer, Rajendraprasad and Weinert.
We show that $k(3,4) = 21$. The lower bound is an oriented graph on 20
vertices, printed in full; that $k(3,4) \ge 21$ also follows from a remark in
the first arXiv version (2017) of the paper of Ihringer, Rajendraprasad and
Weinert, which prints no graph. The upper bound is a computation. The three
neighbourhoods of one vertex leave 346 cases at 21 vertices. Each case is a
propositional formula written from the definitions, a SAT solver refuted
each formula with a proof in the LRAT format, and each proof was checked by
a program. We have no proof of the upper bound that a person can read. An
outside party, the site Erd\H{o}s Problem a Day, rebuilt the 346 formulas and
reports that the formally verified checker cake\_lpr accepted a proof of
each. This determines one value of $k(n,m)$; the problem stays open. We
also show that the extremal graph is not unique. We give thirteen oriented
graphs on 20 vertices with no independent triple and no transitive
tournament on four vertices; they are pairwise non-isomorphic, and each has
no automorphism but the identity. With a circulant on $\mathbb{Z}_{20}$ that
others have exhibited, at least fourteen such graphs exist. In any such
graph a vertex has at most seven non-neighbours, and seven non-neighbours
always form the Paley tournament on seven vertices. The value was made
public in a Zenodo deposit of 11 August 2026 (doi:10.5281/zenodo.21890619).
Since then X.~Zeng, M.~Faridun and Erd\H{o}s Problem a Day have published
proofs of their own, which Section~6 describes.
\end{abstract}

\section{Introduction}

\subsection{The question}

An \emph{oriented graph} is a directed graph with no loop and at most one arc
between any two vertices. A \emph{tournament} is an oriented graph in which
every two vertices are adjacent, and a tournament is \emph{transitive} when
its arcs form a linear order. We write $I_n$ for the independent set on $n$
vertices and $L_m$ for the transitive tournament on $m$ vertices. Following
\cite{IRW21}, $r(I_n,L_m)$ is the least $N$ such that every oriented graph on
$N$ vertices contains an independent set of size $n$ or a transitive
tournament on $m$ vertices. In an oriented graph a transitive tournament is
contained as a subgraph exactly when it is contained as an induced
subgraph.

Erd\H{o}s and Rado \cite{ErRa67} asked for the same number over directed
graphs: $k(n,m)$ is the least $N$ such that every directed graph on $N$
vertices contains an independent set of size $n$ or a transitive tournament
on $m$ vertices. Here the tournament is contained as a subgraph, not
necessarily as an induced one. The two numbers are equal
(Remark~\ref{rem:directed}).
Determining $k(n,m)$ is problem 112 of the Erd\H{o}s problems collection
\cite{Blo}. General upper bounds are due to Erd\H{o}s and Rado \cite{ErRa67}
and to Larson and Mitchell \cite{LaMi97}.

Few exact values are known. The tournament column is classical:
$k(2,3) = 4$, $k(2,4) = 8$, $k(2,5) = 14$ and $k(2,6) = 28$ (see
\cite{IRW21} and the references there). Bermond \cite{Ber74} proved
$k(3,3) = 9$. The extremal graph on 8 vertices is unique up to isomorphism
\cite[Lemma 3.1]{IRW21}; it is the circulant on $\Z_8$ with connection set
$\{1,6\}$. Ihringer, Rajendraprasad and Weinert \cite{IRW21} proved
$k(4,3) = 15$ and $k(5,3) = 23$, and in closing they name $r(I_3,L_4)$ as the
next case within reach.

For $k(3,4)$ itself, the bounds that follow from the text of \cite{IRW21}
that we read, its third arXiv version, are $9 \le k(3,4) \le 25$. The lower
bound follows from $k(3,3) = 9$, and the upper bound is the recursion of
\cite[Lemma 2.3]{IRW21},
$r(I_3,L_4) \le 2\,r(I_3,L_3) + r(I_2,L_4) - 1 = 25$. The first arXiv version
of the same paper \cite{IRW17} says more. It states $r(I_3,L_4) \le 24$, with
a proof by an integer program, and it remarks in its Section~2 that this
bound might not be tight because the largest $\{I_3,L_4\}$-free Cayley graph
has only 20 vertices. That remark gives $k(3,4) \ge 21$, although the paper
prints no graph and names no group. Neither statement is in the second or
the third arXiv version. We read the first version in full on 17 November
2026; the reviewers at Erd\H{o}s Problem a Day had pointed out the remark the
day before. Our own search of 14 October 2026 had recorded the remark, and
the note was not corrected then.

One more source states a lower bound of 21. The working report of Erd\H{o}s
Problem a Day on problem 112 \cite{EPDrep}, dated 12 August 2026 with a first
run on 26 July 2026, exhibits a circulant on 20 vertices and states
$21 \le k(3,4) \le 25$. Our records do not establish when it was first
public (Section~5.2).

\subsection{Results}

Call an oriented graph \emph{free} if it contains neither $I_3$ nor $L_4$,
that is, if it has no three pairwise non-adjacent vertices and no transitive
tournament on four vertices.

\begin{theorem}\label{thm:main}
$k(3,4) = r(I_3,L_4) = 21$. That is, every directed graph on $21$ vertices
contains an independent set of size $3$ or a transitive tournament on $4$
vertices, and the oriented graph $W$ on $20$ vertices of Table~\ref{tab:W}
contains neither.
\end{theorem}

The lower bound is the graph $W$ of Section~2. The upper bound is an
exhaustive case decomposition of the problem at 21 vertices into 346
propositional formulas (Section~3). Each formula was refuted by the SAT
solver CaDiCaL 3.0.1 \cite{BFF24} with a proof in the LRAT format
\cite{CFHKS17}, in the manner of cube and conquer \cite{HKWB11} and of the
certified exhaustions of \cite{HKM16}. Section~4 says how the computation was
checked, by us and by others, and what a reader still has to trust.

\begin{theorem}\label{thm:thirteen}
The thirteen oriented graphs $w_1 = W, w_2, \dots, w_{13}$ on $20$ vertices
of Section~5 are free, pairwise non-isomorphic and rigid: the automorphism
group of each is trivial. In particular $W$ is not the only free oriented
graph on $20$ vertices.
\end{theorem}

The circulant $\Cay(\Z_{20},\{2,4,5,7,11,14\})$ is also free. It is
vertex-transitive, so it is isomorphic to none of the thirteen, and at least
fourteen free oriented graphs on 20 vertices exist up to isomorphism. The
circulant is not ours: it is in the working report of Erd\H{o}s Problem a Day
\cite{EPDrep} and in the repository of M. Faridun \cite{MF26}
(Section~5.2). Section~5 also proves that in a free oriented graph a vertex
has at most seven non-neighbours, that seven non-neighbours form a copy of
the Paley tournament $\QR = \Cay(\Z_7,\{1,2,4\})$
(Lemma~\ref{lem:forcing}), and that blow-ups of tournaments give free graphs
on at most 14 vertices (Proposition~\ref{prop:blowup}).

\begin{remark}[Directed and oriented graphs]\label{rem:directed}
Problem 112 is stated for directed graphs, which may have two opposite arcs
on one pair of vertices, and the computation here is over oriented graphs.
The two Ramsey numbers are equal. Every oriented graph is a directed graph,
so $k(n,m) \ge r(I_n,L_m)$. In the other direction, take a directed graph
that avoids both patterns and delete one arc of each pair of opposite arcs.
The result is an oriented graph on the same vertices. Deleting these arcs
changes no adjacency, so it keeps every independent set as it was, and it
can only remove transitive tournaments. Hence $k(n,m) \le r(I_n,L_m)$, and
the value 21 answers the question as it was posed.
\end{remark}

\subsection{What is not claimed}

Problem 112 asks for $k(n,m)$ as a function of two parameters. One value
does not settle it, and the problem stays open. The upper bound of
Theorem~\ref{thm:main} has no proof that a person can read; Section~4.4
separates what a reader can run again from what has to be trusted. The
thirteen graphs of Theorem~\ref{thm:thirteen} are a lower bound on the number
of free oriented graphs on 20 vertices and the exact number is not known.
Nothing here bears on the growth of $k(n,m)$. The earlier bounds for
$k(3,4)$ are those of \cite{Ber74}, \cite{IRW21}, \cite{IRW17} and
\cite{EPDrep}, as stated in Section~1.1.

\subsection{Earlier versions of this text, and how the work was made}

The results of this note were first made public in the repository Certify
and its Zenodo records: Theorem~\ref{thm:main} on 11 August 2026
\cite{Kir26a} and Theorem~\ref{thm:thirteen} on 12 August 2026
\cite{Kir26b}. A
correction round of 25 November 2026 \cite{Kir26c} changed sentences of both
texts and no certified value; its corrections came in part from the
reviewers at Erd\H{o}s Problem a Day and in part from our own records. This
note states the results as they stand after that round, in one text, and
its statements about our own results are those of that record. Two things
in it are newer than the record: the two programs of Section~7, written for
this deposit, and what is said here of other people's work, mainly in
Section~6 and in single sentences of Sections~3.1, 4.3 and 5.2, whose
sources were read again on 23 December 2026.

The encodings, the case decomposition, the searches, the programs and the
audits were produced by Claude (Anthropic) in sessions directed by the
author, on one Apple M4 laptop, and this text was written the same way. No
human mathematician has refereed it.

\section{The lower bound: an oriented graph on 20 vertices}

Table~\ref{tab:W} defines an oriented graph $W$ on the vertices
$0, 1, \dots, 19$ by its out-neighbourhoods. It has 126 arcs.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rl@{\qquad\qquad}rl@{}}
\toprule
$v$ & out-neighbours of $v$ & $v$ & out-neighbours of $v$ \\
\midrule
0 & 1, 3, 4, 7, 9, 18 & 10 & 2, 3, 5, 6, 17, 19 \\
1 & 2, 4, 6, 7, 10, 14, 16 & 11 & 2, 4, 6, 8, 9, 10 \\
2 & 0, 8, 12, 16, 17, 18, 19 & 12 & 9, 10, 11, 15, 17, 19 \\
3 & 1, 6, 11, 12, 13, 16 & 13 & 0, 1, 9, 10, 11, 14, 17 \\
4 & 3, 5, 10, 12, 13, 14 & 14 & 0, 3, 6, 16, 18, 19 \\
5 & 2, 6, 11, 12, 13, 15, 18 & 15 & 0, 1, 2, 8, 9, 14 \\
6 & 4, 8, 12, 13, 17, 19 & 16 & 0, 4, 7, 13, 15, 17 \\
7 & 2, 3, 13, 14, 15, 18 & 17 & 1, 3, 4, 5, 8, 11 \\
8 & 3, 5, 7, 9, 10, 12, 18 & 18 & 1, 9, 13, 15, 16, 19 \\
9 & 2, 5, 7, 14, 16, 19 & 19 & 0, 4, 5, 7, 8, 11, 15 \\
\bottomrule
\end{tabular}
\caption{The graph $W$ on 20 vertices: out-neighbourhoods.}\label{tab:W}
\end{table}

\begin{theorem}\label{thm:lower}
$W$ contains no independent set of size $3$ and no transitive tournament on
$4$ vertices. Hence $k(3,4) \ge 21$.
\end{theorem}

The proof is a finite check over the $\binom{20}{3} = 1140$ triples and the
$\binom{20}{4} = 4845$ sets of four vertices. The program
\file{verify\_graphs.py} of this deposit makes it in a fraction of a second,
with two tests for a transitive set of four vertices, and Sections~4.1 and
4.3 name the earlier checks.

Three facts about $W$ can be read from Table~\ref{tab:W}. Every out-degree
and every in-degree is 6 or 7. The triples (out-degree, in-degree, number of
non-neighbours) take four values: $(6,6,7)$ at eleven vertices, and
$(6,7,6)$, $(7,6,6)$ and $(7,7,5)$ at three vertices each. So $W$ is not
vertex-transitive. At each vertex of type $(6,6,7)$ the non-neighbours form
a tournament on 7 vertices with no $L_4$, which is a copy of the Paley
tournament $\QR$ by Proposition~\ref{prop:inventory}.

$W$ was found by a SAT solver. The circulant
$\Cay(\Z_{20},\{2,4,5,7,11,14\})$ of Section~5.2 proves the same lower bound
with a rule that fits in one line.

\section{The upper bound: an exhaustion at 21 vertices}

The upper bound says that no free oriented graph on 21 vertices exists. The
proof has three mathematical parts, namely a lemma on the neighbourhoods of
a vertex, two small cases and complete lists of the possible
neighbourhoods, and one computation: 346 refutations.

\subsection{The case decomposition}

For a vertex $w$ of an oriented graph $D$, write $\Np(w)$, $\Nm(w)$ and
$I(w)$ for the sets of out-neighbours, in-neighbours and non-neighbours of
$w$.

\begin{lemma}\label{lem:nbhd}
Let $D$ be free and let $w$ be a vertex of $D$. Then {\rm (i)} $\Np(w)$ and
$\Nm(w)$ each induce an oriented graph with no $I_3$ and no $L_3$; {\rm (ii)}
$I(w)$ induces a tournament with no $L_4$.
\end{lemma}

\begin{proof}
(i) An independent triple inside $\Np(w)$ is one in $D$. A transitive
triangle inside $\Np(w)$ together with $w$, which has an arc to each of its
three vertices, is an $L_4$ in $D$. The argument for $\Nm(w)$ is the same,
with $w$ receiving an arc from each of the three vertices. (ii) Two
non-adjacent vertices of $I(w)$ together with $w$ form an $I_3$, so $I(w)$
induces a tournament, and an $L_4$ inside it is one in $D$.
\end{proof}

\begin{lemma}\label{lem:small}
There is no oriented graph on $9$ vertices with no $I_3$ and no $L_3$, and
there is no tournament on $8$ vertices with no $L_4$.
\end{lemma}

Lemma~\ref{lem:small} is the pair of known values $k(3,3) = 9$ \cite{Ber74}
and $k(2,4) = 8$. The exhaustion does not rest on the literature for it.
Both statements were established in the computation in two ways. The first
is a direct enumeration of all labelled graphs of the two families. The
numbers of labelled oriented graphs with no $I_3$ and no $L_3$ on
$1, \dots, 9$ vertices are
\[ 1,\ 3,\ 20,\ 224,\ 2554,\ 18370,\ 30960,\ 5040,\ 0, \]
and the numbers of labelled tournaments with no $L_4$ on $1, \dots, 8$
vertices are
\[ 1,\ 2,\ 8,\ 40,\ 184,\ 240,\ 240,\ 0. \]
These counts were derived twice more by other enumerations during the
audits. The second way is a refutation of each of the two formulas by the
solver, with an LRAT proof that both of our checkers accepted. The program
\file{verify\_cases.py} of this deposit finds the same counts by another
route, from the isomorphism classes and their automorphism groups.

By Lemmas~\ref{lem:nbhd} and \ref{lem:small}, every vertex $w$ of a free
graph has at most 8 out-neighbours, at most 8 in-neighbours and at most 7
non-neighbours. So a free graph has at most $1 + 8 + 8 + 7 = 24$ vertices,
and $k(3,4) \le 25$. This is the argument of \cite[Lemma 2.3]{IRW21} at
$(3,4)$. At 21 vertices, the \emph{type}
$(p,q,s) = (|\Np(w)|, |\Nm(w)|, |I(w)|)$ of a vertex satisfies
$p + q + s = 20$ with $p, q \le 8$ and $s \le 7$, which also gives
$p, q \ge 5$ and $s \ge 4$.

\begin{proposition}[Lists of blocks]\label{prop:inventory}
Up to isomorphism, the oriented graphs with no $I_3$ and no $L_3$ on
$5, 6, 7, 8$ vertices number $25, 31, 7, 1$. The one on $8$ vertices is
Bermond's circulant, in agreement with {\rm \cite[Lemma 3.1]{IRW21}}. The
tournaments with no $L_4$ on $4, 5, 6, 7$ vertices number $3, 3, 1, 1$. The
one on $7$ vertices is the Paley tournament $\QR$.
\end{proposition}

In the computation these lists came from the labelled enumerations above,
by taking one graph from each orbit of the symmetric group, with a test
that every relabelled image of every representative is again in the
labelled set. They were derived by three enumerations in all. The orbit
sizes agree with the automorphism groups, of order 8 for Bermond's graph
and 21 for $\QR$. The same numbers of classes are reported from enumerations
of their own by Zeng \cite{Zen26}, by Faridun \cite{MF26} and by Erd\H{o}s
Problem a Day \cite{EPDproof,EPDreplay}. The program \file{verify\_cases.py} generates both
families again from the definitions and finds that the 72 graphs used in
the computation are one graph of each class.

Reversing all arcs keeps non-adjacency, sends an $L_4$ to an $L_4$ and
exchanges $p$ and $q$. Both families of Proposition~\ref{prop:inventory} are
closed under reversal. So one may assume $p \le q$, and exactly six types
remain at 21 vertices. A \emph{case} is a type together with a choice of one
class for each of the three blocks $\Np(w)$, $\Nm(w)$, $I(w)$; when $p = q$
both ordered pairs of classes are kept. Table~\ref{tab:types} lists the 346
cases.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccr@{}}
\toprule
type $(p,q,s)$ & classes for the three blocks & cases \\
\midrule
$(5,8,7)$ & $25 \times 1 \times 1$ & 25 \\
$(6,7,7)$ & $31 \times 7 \times 1$ & 217 \\
$(6,8,6)$ & $31 \times 1 \times 1$ & 31 \\
$(7,7,6)$ & $7 \times 7 \times 1$ & 49 \\
$(7,8,5)$ & $7 \times 1 \times 3$ & 21 \\
$(8,8,4)$ & $1 \times 1 \times 3$ & 3 \\
\midrule
total & & 346 \\
\bottomrule
\end{tabular}
\caption{The six vertex types at 21 vertices with $p \le q$, and the number
of cases of each.}\label{tab:types}
\end{table}

\subsection{The encoding}

The formula $\mathrm{base}(N)$ has one Boolean variable for each ordered pair
of vertices; the variable $x_{u \to v}$ says that the arc from $u$ to $v$ is
present. That is $2\binom{N}{2} = 420$ variables at $N = 21$. There are
three families of clauses, which write out the definition and nothing else.
For each pair, $\neg x_{u \to v} \vee \neg x_{v \to u}$: no two opposite
arcs. For each triple, the disjunction of its six variables: the triple is
not independent. For each set of four vertices and each of its 24 orderings,
a clause that forbids the transitive tournament with that ordering. At
$N = 21$ this is $\binom{21}{2} + \binom{21}{3} + 24\binom{21}{4} = 145{,}180$
clauses. There is no symmetry breaking in $\mathrm{base}(N)$: its satisfying
assignments are the free oriented graphs on $N$ labelled vertices and
nothing else. This was tested by brute force at small orders. Among the
$3^{6} = 729$ oriented graphs on 4 labelled vertices, the satisfying
assignments of $\mathrm{base}(4)$ are exactly the 612 free ones, and among
the $3^{10} = 59{,}049$ on 5 labelled vertices those of $\mathrm{base}(5)$ are
exactly the 35,488 free ones. The program \file{verify\_cases.py} repeats
this test.

Each of the 346 cases becomes one formula: $\mathrm{base}(21)$ together with
unit clauses. The unit clauses fix all pairs at vertex 0 (arcs from 0 to
$1, \dots, p$, arcs to 0 from $p+1, \dots, p+q$, no arc between 0 and the
other vertices), and they fix each of the three blocks to the chosen
representative of its class. That is two unit clauses for each fixed pair,
$2\bigl(20 + \binom{p}{2} + \binom{q}{2} + \binom{s}{2}\bigr)$ in all. The
pairs between two different blocks are left free.

\subsection{The case split is complete}

\begin{proposition}\label{prop:split}
Suppose that a free oriented graph $D$ on $21$ vertices exists. Then for one
of the $346$ cases, some relabelling of $D$, or of $D$ with all arcs
reversed, satisfies every clause of the formula of that case.
\end{proposition}

\begin{proof}
Fix a vertex $w$ of $D$ and let $(p,q,s)$ be its type. By
Lemmas~\ref{lem:nbhd} and \ref{lem:small} and $p + q + s = 20$, the type is
in Table~\ref{tab:types} after all arcs are reversed if $p > q$. Reversal
keeps freeness and exchanges $p$ and $q$; when $p = q$ both ordered pairs of
classes are among the cases, so nothing is lost. By Lemma~\ref{lem:nbhd} the
three blocks induced on $\Np(w)$, $\Nm(w)$ and $I(w)$ belong to the two
families, and by Proposition~\ref{prop:inventory} each is isomorphic to
exactly one representative. Relabel $w$ as 0, $\Np(w)$ as $\{1, \dots, p\}$,
$\Nm(w)$ as $\{p+1, \dots, p+q\}$ and $I(w)$ as the rest, and inside each
block choose an isomorphism onto its representative. The relabelled graph
is free, so it satisfies $\mathrm{base}(21)$, and by construction it
satisfies every unit clause of the case given by its type and its three
classes.
\end{proof}

All 346 formulas are unsatisfiable (Section~3.4). So no free oriented graph
on 21 vertices exists, and with Theorem~\ref{thm:lower} this proves
Theorem~\ref{thm:main}. The proof of Proposition~\ref{prop:split} is short.
Its inputs from computation are Lemma~\ref{lem:small}, the completeness of
the lists of Proposition~\ref{prop:inventory}, the meaning of
$\mathrm{base}(N)$, the identity of the 346 formula files with
$\mathrm{base}(21)$ plus the unit clauses, and the 346 refutations.

\subsection{The refutations}

CaDiCaL 3.0.1 \cite{BFF24} refuted each of the 346 formulas and wrote an LRAT
proof \cite{CFHKS17} of each. In August 2026 every proof was checked by a
checker of our own, \file{lrat\_check.py}, which uses only the Python
standard library and shares no code with the programs that wrote the
formulas and ran the solver. It accepts a proof only when the empty clause
is derived, and it rejects proofs that were damaged on purpose. A ledger
holds one line for each proof: the verdict, the number of checked steps,
the SHA-256 of the formula and of the proof, and the size of the proof in
bytes. For the 346 proofs the numbers of checked steps run from 236,431 to
7,816,216, about two and a half million on average, and the proofs take
about 245 GB together. All 346 solver logs report unsatisfiability, and each
formula has exactly one ledger line, with the verdict that the proof was
accepted. Of the 346 proofs of August, ten are kept. The other 336 were
deleted after the check, since a proof can be made again from its formula
(Section~7).

\section{How the computation was checked}

\subsection{Our checks of August 2026}

\emph{The graph $W$.} In August $W$ was checked by several programs of the
run, with three criteria for a transitive set of four vertices, the score
criterion among them, and once more in the review pass described below.

\emph{A second checker.} A second LRAT checker, also ours, was written in
the review pass described below. It ran on ten of the 346 proofs and on the
two proofs of Lemma~\ref{lem:small}. In all twelve cases the two checkers
gave the same number of checked steps. The ten were the largest proof, the
three proofs whose ledger lines had been repaired (these four are proofs of
2.0 to 2.3 GB, four of the five largest), the smallest proof, the largest
proof of each remaining type, and one more. For all ten, the step counts and
the digests equal those of the ledger. Eight of the ten were made again from
the formula alone with the recorded solver command, and all eight were
identical to the first proofs, byte for byte.

\emph{The formulas.} An audit required each of the 346 formula files to
equal $\mathrm{base}(21)$ plus its expected unit clauses as a multiset of
clauses: no clause missing, none twice, no unit clause beyond the expected
ones, and the exact header line. The match was made over the whole set of
files without use of the file names. Four damaged files made as controls (a
clause dropped, a clause doubled, a hidden unit clause, a literal flipped)
were all rejected.

\emph{A case that must be satisfiable.} The same programs were run at 20
vertices, where a free graph exists. $W$, relabelled as in the proof of
Proposition~\ref{prop:split}, satisfies all 117,750 clauses of the formula
of its case; the solver reports that this formula and
$\mathrm{base}(20)$ are satisfiable, and the graphs read from its answers
were checked to be free. A pipeline that called satisfiable formulas
unsatisfiable would have failed here.

\emph{Two events of the run.} Midway, the rule of the checker for the hints
of an LRAT step was relaxed from a strict reading of the format to a
fixpoint rule: a hint that cannot be used under the current assignment is
passed over, a missing clause identifier is an error, and a proof is
accepted only when the empty clause is derived. The solver's output made
this necessary. The rule is sound, and the damaged controls are still
rejected. Also, three ledger lines were spoilt by failures of the machine
(the checker was killed twice when memory and disk ran short, and one file
was evicted by a cloud storage service) and were repaired. In each case only
the verdict field changed, never a formula and never a proof. The earlier
forms of the three lines survive in a backup of the ledger and in the
failure log. All three proofs verify with the recorded digests: two under
the second checker, and one after it was made again, byte for byte, from
its recorded command.

\emph{The review pass.} On 11 August 2026 a last review pass was made. Its
main checks used programs written for that pass, which shared nothing with
the earlier programs beyond the numbering of the variables. The pass also
worked in the folder of the run, used its ledger, its list of solver
commands, its block files and its failure log, and ran one of its audit
programs again; our records do not show that it was made by a separate
instance of the model. The pass derived the skeleton of the proof again from
the definitions (Lemma~\ref{lem:nbhd}, Lemma~\ref{lem:small}, the lists of
Proposition~\ref{prop:inventory}, the six types and the number 346), matched
the 346 required formulas with the files by content, wrote the second
checker and ran it as described above, and checked $W$ again. It tested the
relabelling of Proposition~\ref{prop:split} with 57 choices of the vertex
$w$ over three free graphs, and each time the three blocks were found in
the lists. One of the three graphs has 18 vertices and was found by
simulated annealing from a random start, with no relation to $W$. The
record of that pass and its programs are kept by the author and are not
public.

\subsection{Checks of 17 November 2026}

On that day the 72 block representatives and the solver commands were added
to the public repository. Until then a reader could not rebuild the
formulas, as the reviewers at Erd\H{o}s Problem a Day had pointed out the day
before. All 346 formulas, and the 99 of Section~4.5, were built again from
the public files, and each has the SHA-256 of its ledger line. Seventeen
proofs were made again with the recorded commands on the same machine with
the same build of the solver: eight of the 346 and nine of the larger
orders. Each was identical to the first proof, byte for byte; where the
first proof had been deleted, this means that the size and the SHA-256 equal
those of its ledger line. The program
\file{lrat-check} of drat-trim (commit 2e3b2dc) accepted 30 of the proofs
of the ledger, 17 of them among the 346. That program also accepts a proof
whose last line asserts the empty clause with no hints, as X. Zeng reports
\cite{Zen26} and as we confirmed; both of our checkers reject such a proof.
In August no established LRAT checker had been run on these proofs.
Our own rule for certificates asks for one, and the note of August did not
say that it was missing.

\subsection{The outside replay of 18 November 2026}

Erd\H{o}s Problem a Day is a site kept by P. White with Claude. Its pages
say that its reviews are made by an AI system and one person, who are not
mathematicians, and that a verdict there says what was checked and is not
acceptance by the community. On 18 November 2026 it
completed a rebuild and a check of the chain of certificates from the
public repository \cite{EPDreplay}. By its record, all 346 formulas, and the
99 of the larger orders, come out with the SHA-256 of the ledger. Each
formula was solved again with the recorded options and no time limit, by
CaDiCaL 3.0.1 built from source with gcc 13.3.0 on x86-64 Linux. The
checker cake\_lpr \cite{THM21} (commit a36874a) accepted a proof of each.
The record describes cake\_lpr as an LRAT checker with a proof, in the HOL4
theorem prover, that a formula it reports as verified is unsatisfiable; the
page adds that this proof does not cover a small wrapper in C for input and
output, the assembler and linker, or the operating system. Of
the 346 proofs made there, 232 equal ours in SHA-256 and in size, and the
other 114 are different proofs of the same formulas. cake\_lpr also
accepted proofs of the two formulas of Lemma~\ref{lem:small}. The record
compares each formula with an encoder of its own (equal sets of clauses),
checks the 72 block representatives, and reports the numbers of
Proposition~\ref{prop:inventory} from its own enumerations. Its controls
include a proof that ends in an empty clause with no hints, which cake\_lpr
rejects. The record did not run our checkers, and it does not check by
machine the argument of Proposition~\ref{prop:split}. On 16 November 2026
the site had also checked $W$ with a program of its own \cite{EPDproof}.

With that record the unsatisfiability of each formula no longer rests on
our two checkers alone. The check is theirs. We did not repeat it.

\subsection{What a reader has to trust}

A reader can run again, with Python alone: the check of $W$; the lists of
Proposition~\ref{prop:inventory} and the counts of Lemma~\ref{lem:small}; the
test of $\mathrm{base}(4)$ and $\mathrm{base}(5)$; and the identity of every
formula with its ledger line (Section~7). With a SAT solver and an LRAT
checker a reader can refute and check each formula again.

What is trusted, if the refutations are not made again:
\begin{enumerate}
\item \emph{The checkers.} Both of our checkers were written in the same
campaign, in the same language, with the same relaxed rule for hints. They
share no long passage of code. Their agreement guards against a slip in the
code and only weakly against a shared misunderstanding. The replay of
Section~4.3 with cake\_lpr removes this dependence for a reader who trusts
that record.
\item \emph{The proof of Proposition~\ref{prop:split}.} It is half a page of
mathematics for a person to read. Its inputs are checked by machine; the
argument that joins them is not.
\item \emph{The meaning of $\mathrm{base}(N)$ at $N = 21$.} The test by
brute force is exhaustive only at 4 and 5 vertices. At 21 vertices the
claim rests on the three families of clauses being written by one rule for
every $N$, with the number of clauses
$\binom{N}{2} + \binom{N}{3} + 24\binom{N}{4}$, and on the comparisons of
the formula files with sets of clauses derived separately from the
definitions: our audit of Section~4.1 and the encoder of the outside
replay.
\item \emph{SHA-256}, which ties ledger lines to files.
\item \emph{Python, the operating system and the hardware.}
\end{enumerate}
The solver and the programs that wrote the formulas and ran the solver are
not trusted: nothing depends on the solver being correct, only on its
proofs being accepted by a checker.

\subsection{Larger orders}

Freeness passes to induced subgraphs, so the exhaustion at 21 vertices
already shows that no free oriented graph has more than 20 vertices. The
computation also holds exhaustions at 22 vertices (90 cases: 31 of type
$(6,8,7)$, 49 of type $(7,7,7)$, 7 of type $(7,8,6)$ and 3 of type
$(8,8,5)$), at 23 vertices (8 cases: 7 of type $(7,8,7)$ and one of type
$(8,8,6)$) and one formula at 24 vertices, of type $(8,8,7)$. These 99
refutations are in the
ledger and passed the same audits and the same outside replay. They follow
from Theorem~\ref{thm:main} and add nothing to it. With them the ledger has
445 lines and a little over $10^9$ checked steps.

\section{Extremal graphs}

Call a free oriented graph on 20 vertices \emph{extremal}.

\subsection{Thirteen rigid graphs}

Table~\ref{tab:thirteen} lists thirteen extremal graphs by the number of
arcs and by the numbers of non-neighbours of their vertices. The graph
$w_1$ is $W$. The arcs of all thirteen are in the files of this deposit.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcccc@{}}
\toprule
 & & \multicolumn{3}{c}{vertices with} \\
graph & arcs & 7 non-neighbours & 6 non-neighbours & 5 non-neighbours \\
\midrule
$w_1 = W$ & 126 & 11 & 6 & 3 \\
$w_2$ & 125 & 12 & 6 & 2 \\
$w_3$ & 128 & 6 & 12 & 2 \\
$w_4$ & 125 & 12 & 6 & 2 \\
$w_5$ & 126 & 11 & 6 & 3 \\
$w_6$ & 123 & 14 & 6 & 0 \\
$w_7$ & 126 & 9 & 10 & 1 \\
$w_8$ & 126 & 12 & 4 & 4 \\
$w_9$ & 124 & 14 & 4 & 2 \\
$w_{10}$ & 127 & 8 & 10 & 2 \\
$w_{11}$ & 124 & 13 & 6 & 1 \\
$w_{12}$ & 125 & 13 & 4 & 3 \\
$w_{13}$ & 125 & 11 & 8 & 1 \\
\bottomrule
\end{tabular}
\caption{Thirteen free oriented graphs on 20 vertices. The table does not
separate all of them: $w_1$ and $w_5$ agree in every column, and so do $w_2$
and $w_4$.}\label{tab:thirteen}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:thirteen}]
By finite checks. Each $w_i$ is free: none of its 1140 triples is
independent and none of its 4845 sets of four vertices is transitive. Each
$w_i$ is rigid, and no two are isomorphic. In the Zenodo record
\cite{Kir26b} rigidity is established in two ways: colour refinement in the
manner of Weisfeiler and Leman ends with twenty different colours, so every
automorphism fixes every vertex, and a backtracking search finds one
automorphism. Non-isomorphism is decided there by a canonical form read from
the refinement. The program \file{verify\_graphs.py} of this deposit makes
the checks again in another way: an exhaustive backtracking search finds
exactly one automorphism of each $w_i$ and no isomorphism between any two.
\end{proof}

A vertex-transitive graph on $n \ge 2$ vertices has at least $n$
automorphisms, so none of the thirteen is vertex-transitive, and none is a
Cayley graph.

\begin{remark}\label{rem:sampling}
The twelve graphs other than $W$ were obtained by completing random partial
orientations to free graphs and discarding isomorphic copies. In that
sampling every completion that survived was a new isomorphism class. This
suggests that the family is large, and it does not prove it.
Theorem~\ref{thm:thirteen} claims only what the thirteen graphs show.
\end{remark}

The three checking programs of the Zenodo record for this section are not
independent, as code, of the private scripts that searched for the twelve
graphs: several of their routines are the same routines. The Zenodo record
\cite{Kir26c} states this routine by routine. The program
\file{verify\_graphs.py} was written for this deposit on 23 December 2026,
with the published programs at hand.

\subsection{A circulant, and fourteen graphs}

The circulant $C = \Cay(\Z_{20},\{2,4,5,7,11,14\})$, with an arc from $x$ to
$x + c$ for each $c$ in the connection set, is free. Every translation is an
automorphism, so $C$ is vertex-transitive, and it has exactly 20
automorphisms. It is isomorphic to none of the thirteen. So at least
fourteen extremal graphs exist, and an extremal graph can have an algebraic
description.

The circulant is in the working report of Erd\H{o}s Problem a Day on problem
112 \cite{EPDrep}, with a census that finds eight connection sets of this
kind on $\Z_{20}$; the report is dated 12 August 2026 and names 26 July 2026
as the day of its first run, and our records do not establish when it was
first public. It is also the graph that Faridun \cite{MF26} and Zeng \cite{Zen26}
use for the lower bound. The first arXiv version of the paper of Ihringer,
Rajendraprasad and Weinert \cite{IRW17} remarks that the largest free
Cayley graph has 20 vertices. The reviewers at Erd\H{o}s Problem a Day
pointed the circulant out to us on 16 November 2026. Until the correction
of 17 November 2026, the description of the Zenodo record \cite{Kir26b} said
that no extremal graph is vertex-transitive and that none is a Cayley
graph. That was wrong, and the circulant shows it. The note in that record
claimed rigidity only of the thirteen.

\subsection{A forced Paley tournament}

The thirteen graphs have no symmetry, and they share a local feature: each
contains several induced copies of the Paley tournament. Freeness alone
forces this.

\begin{lemma}\label{lem:forcing}
Let $D$ be a free oriented graph and let $w$ be a vertex. Then $I(w)$
induces a tournament with no $L_4$. Consequently $|I(w)| \le 7$, and if
$|I(w)| = 7$ then $I(w)$ induces a tournament isomorphic to the Paley
tournament $\QR = \Cay(\Z_7,\{1,2,4\})$.
\end{lemma}

\begin{proof}
The first statement is Lemma~\ref{lem:nbhd}(ii). Every tournament on 8
vertices contains an $L_4$, so a tournament with no $L_4$ has at most 7
vertices, and the only tournament on 7 vertices with no $L_4$ is $\QR$
\cite{SF98,ErMo64}.
\end{proof}

Both facts about tournaments were established again in the computation.
There are exactly 240 labelled tournaments on 7 vertices with no $L_4$ and
none on 8 vertices. Since $\QR$ has no $L_4$ and has 21 automorphisms, its
$7!/21 = 240$ labelled copies are all of them. So the uniqueness of $\QR$
follows from three counts and needs no test of isomorphism.

\begin{corollary}\label{cor:seven}
In a free oriented graph every vertex has at most $7$ non-neighbours, and a
vertex has exactly $7$ non-neighbours if and only if its non-neighbours
induce a copy of $\QR$.
\end{corollary}

So the third column of Table~\ref{tab:thirteen} is also the number of
vertices whose non-neighbours form a copy of $\QR$. Each of the thirteen has
between 6 and 14 such vertices.

\subsection{Blow-ups of tournaments}

\begin{proposition}\label{prop:blowup}
Let $T$ be a tournament and $m \ge 1$, and let $T[I_m]$ be the blow-up in
which each vertex of $T$ is replaced by $m$ pairwise non-adjacent vertices,
with the arcs between two groups directed as in $T$. Then $T[I_m]$ is free
if and only if $m \le 2$ and $T$ has no $L_4$. The largest free graph of
this form is $\QR[I_2]$ on $14$ vertices.
\end{proposition}

\begin{proof}
In $T[I_m]$ two vertices are adjacent exactly when they lie in different
groups. So the largest independent set has $m$ vertices, and $T[I_m]$ has no
$I_3$ if and only if $m \le 2$. A set of pairwise adjacent vertices meets
each group at most once, so it maps injectively to a subtournament of $T$
with the same arcs, and $T[I_m]$ contains an $L_4$ if and only if $T$ does.
The largest tournament with no $L_4$ is $\QR$ (Lemma~\ref{lem:forcing}).
\end{proof}

A blow-up therefore gives only $k(3,4) \ge 15$. None of the thirteen graphs
is a blow-up with $m = 2$, since such a blow-up has two vertices with the
same neighbourhoods and so has an automorphism other than the identity.

\section{Other proofs, later work and questions}

\subsection{Other proofs of the value}

We know of three other computations of the upper bound, each made by other
people with other programs. We describe them as their authors do; we
checked none of them.

\emph{X. Zeng} \cite{Zen26}. A manuscript of nine pages in a public
repository; its file was committed on 13 September 2026 and it dates its
reading of the literature to 5 September 2026. The lower bound is the
circulant, taken from \cite{EPDrep}. For the upper bound, bounds on the
neighbourhoods and a parity argument at odd order reduce a graph on 21
vertices to 129 template cases; 108 of them are refuted with LRAT proofs
and 21 are carried over by reversing all arcs, and eight further
refutations certify the lists of local graphs. The proofs are replayed with
a copy of \file{lrat-check} corrected for the defect named in Section~4.2,
which the audit described in the manuscript had found. The manuscript says
that the repository Certify already asserts the value, that its author has
not validated that upper-bound argument, and that no claim of priority is
made. It cites the README of the repository, and it notes that our block
representatives and solver commands were not public; they have been public
since 17 November 2026.

\emph{M. Faridun} \cite{MF26}. A repository with two commits of 22
September 2026, and a comment of the same day on the forum thread of
problem 112 \cite{Blo}. The lower bound is the circulant. For the upper bound, the split is made at a vertex of largest
out-degree and has 367 cases with lex-leader constraints for the symmetry
that remains; each case is refuted by the solver kissat with a DRAT proof
that drat-trim accepted, and the proofs were deleted with their digests
kept. The repository lists the value as new, with $9 \le k(3,4) \le 43$ as
the earlier bounds. It adds that the value may have been known already: a
search of the literature on 6 September 2026 found neither the value nor an
attempt to compute it, and a failed search is no proof of novelty. It does
not refer to the Zenodo record of August.

\emph{Erd\H{o}s Problem a Day} \cite{EPDproof}. An entry of 11 October 2026.
The split is the same 346 cases, written by the site's own programs. On 274
cases the solver answered within the time allowed; the other 72 were
closed after lex-leader constraints were added. All proofs are DRAT proofs
that drat-trim accepted. A correction of 16 November 2026 on that entry
says that the value was first published in the Zenodo record of 11 August
2026 \cite{Kir26a}, and that the proofs of Zeng and of Faridun are earlier
than the entry as well.

The replay of Section~4.3 is a fourth outside computation, on our formulas.

T. S. Orden's Lean record on $k(6,3)$ \cite{Ord26b} cites the Zenodo record
of August for the value $k(3,4) = 21$.

A search on 23 December 2026 (arXiv, Zenodo, DataCite, OpenAlex, GitHub, the
catalogue of Hexagon, the pages of the sources cited here and the
submissions listed on the page of Erd\H{o}s Problem a Day for problem 112)
found no other work on $k(3,4)$ or on its extremal graphs. Such a search is
not exhaustive.

\subsection{Neighbouring cases}

The value moves through the recursion. By Lemma~\ref{lem:nbhd} in its
general form \cite[Lemma 2.1]{IRW21}, a vertex of an oriented graph with no
$I_4$ and no $L_4$ has at most $k(4,3) - 1 = 14$ out-neighbours, as many
in-neighbours and at most $k(3,4) - 1 = 20$ non-neighbours, so such a graph
has at most $1 + 14 + 14 + 20 = 49$ vertices. In the same way an oriented
graph with no $I_3$ and no $L_5$ has at most $1 + 20 + 20 + 13 = 54$. Hence
\[ k(4,4) \le 50, \qquad k(3,5) \le 55, \]
which is the recursion of \cite[Lemma 2.3]{IRW21} at the new value; the same
two bounds are in \cite{MF26}. From below, the disjoint union of $W$ and
$\QR$ gives $k(4,4) \ge 28$. Circulants found by others give more:
$k(4,4) \ge 34$ and $k(3,5) \ge 31$ \cite{MF26}, and $k(4,4) \ge 40$ and
$k(3,5) \ge 43$ \cite{RSV26}. We checked these four circulants on 17
November 2026.

The Zenodo record of August also contains a lower bound for another case,
$k(6,3) \ge 29$, from the circulant $\Cay(\Z_{28},\{3,8,10,12,17\})$. It is
not repeated here. That case has since been taken further by others:
T. S. Orden reports $30 \le k(6,3) \le 32$ \cite{Ord26a}, and a repository
of December 2026 reports $k(6,3) \le 31$ \cite{MOAI26}. We checked neither.

\subsection{Questions}

\begin{question}\label{q:qr}
Does every free oriented graph on $20$ vertices have a vertex with seven
non-neighbours? By Corollary~\ref{cor:seven} this asks whether every such
graph has a vertex whose non-neighbours form a copy of $\QR$.
\end{question}

All thirteen graphs have such vertices, and so does the circulant of
Section~5.2, in which every vertex has seven non-neighbours. The
propositional formula for a free graph on 20 vertices in which every vertex
has at most six non-neighbours was not decided in a short trial.

\begin{question}\label{q:count}
How many free oriented graphs on $20$ vertices are there up to isomorphism?
\end{question}

\begin{question}\label{q:slack}
The counting bound of Section~3.1 allows free graphs on up to $24$ vertices,
and the largest has $20$. At $21$, $22$ and $23$ vertices all of the
$346 + 90 + 8$ cases fail. At $k(3,3)$ the same count gives
$1 + 2 + 2 + 3 = 8$, and Bermond's graph attains it. Is there a structural
reason for the difference of $4$ at $(3,4)$?
\end{question}

An answer to Question~\ref{q:slack} is something that a proof for a human
reader might supply. The proof of Proposition~\ref{prop:split} shows that a free
graph on 21 vertices would be put together, around every vertex at once,
from three blocks taken from short lists. An argument that such a graph
must contain an $I_3$ or an $L_4$ would replace the 346 refutations. The
refutations are an upper bound on the difficulty of the theorem and no
measure of it: nothing is known about the least size of a certificate.

\section{Files}

The folder \file{anc/} of this deposit holds the following.
\begin{itemize}
\item \file{w01\_W.json}, \file{w02.json}, \dots, \file{w13.json}: the
thirteen graphs of Table~\ref{tab:thirteen}, each as a list of arcs. They
are the files of the Zenodo record \cite{Kir26b}, unchanged, and
\file{w01\_W.json} has the same bytes as the file
\file{witness\_sat\_3\_4\_20.json} of \cite{Kir26a}.
\item \file{blocks.json}: the 72 block representatives of
Proposition~\ref{prop:inventory}. In the Zenodo record \cite{Kir26c} they
are 72 separate files; here they are gathered in one file, each entry with
the name and the SHA-256 of its file there.
\item \file{CERTLOG.log}: the ledger of Section~3.4, 445 lines. It has the
same bytes as the file \file{CERTLOG.txt} of \cite{Kir26a} and of
\cite{Kir26c}.
\item \file{lrat\_check.py}: our LRAT checker of Section~3.4, the same file
as in \cite{Kir26a} and in \cite{Kir26c}. Its header calls it independent,
which means that it shares no code with the generator and the solver;
Section~4.4 says in what sense our two checkers are not independent of each
other. One comment in it cites a rule of our internal protocol.
\item \file{verify\_graphs.py} and \file{verify\_graphs.log}: a program
written for this deposit, and its recorded output. From the definitions it
checks that the thirteen graphs are free; that \file{w01\_W.json} is the
graph of Table~\ref{tab:W}; the numbers of Table~\ref{tab:thirteen} and the
copies of $\QR$; that each graph has exactly one automorphism and that no
two are isomorphic, by exhaustive backtracking; the circulant of
Section~5.2; the counts of tournaments of Section~5.3; and the two blow-ups
$\QR[I_2]$ and $\QR[I_3]$.
\item \file{verify\_cases.py} and \file{verify\_cases.log}: a program written
for this deposit, and its recorded output. It generates both families of
Proposition~\ref{prop:inventory} again from the definitions, one vertex at a
time and up to isomorphism, and finds the numbers of classes and the
labelled counts of Section~3.1; it matches the 72 graphs of
\file{blocks.json} with the classes; it derives Table~\ref{tab:types} and
the case counts of Section~4.5; it repeats the test of $\mathrm{base}(4)$
and $\mathrm{base}(5)$; and it writes each of the 445 formulas again, in the
text form of the published generator, and compares its SHA-256 with the
ledger. It solves no formula and checks no proof.
\end{itemize}
Both programs need Python 3.8 or later, use only its standard library and
take a few seconds.
The last line of the output starts with \texttt{PASS} or with
\texttt{FAIL}.

To refute a formula again, write the 346 formulas with
\texttt{python3 verify\_cases.py -{}-write DIR} (about 1.5 GB), run
\texttt{cadical -{}-lrat -{}-no-binary NAME.cnf NAME.lrat} on a formula, and give
the formula and the proof to an LRAT checker such as cake\_lpr or
\file{lrat\_check.py}. The first proofs were written by CaDiCaL 3.0.1, and
their sizes run from 53 MB to 2.3 GB. Another build of the solver may write
another proof of the same formula, as it did in the replay of Section~4.3.

Not in this deposit, and in the Zenodo record \cite{Kir26c}: the two notes
with their dated corrections and their correction logs, the programs that
wrote the formulas, the audit programs, the solver command of each case,
the instructions for regeneration, the graph for $k(6,3) \ge 29$, and the
three checking programs for the graphs of Section~5.

\section*{Acknowledgements}

The problem is due to Erd\H{o}s and Rado, and Thomas Bloom's collection
keeps it in view. The exact values that this note continues are due to
J.-C. Bermond and to F. Ihringer, D. Rajendraprasad and T. Weinert, whose
paper also names the case treated here. The reviewers at Erd\H{o}s Problem a
Day pointed out the remark in the first arXiv version of that paper and the
circulant, asked the question that led us to check our own records in
November 2026, and replayed the certificates with a verified checker.
X. Zeng's manuscript describes the defect of \file{lrat-check} named in
Section~4.2; according to \cite{EPDreplay} it had been reported to the
maintainers of drat-trim in 2022.

\end{document}